\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,top=26mm,bottom=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,xcolor,graphicx}
\definecolor{ink}{HTML}{142E45}
\definecolor{blue}{HTML}{11577C}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={The first three Robin eigenvalues do not determine a triangle},
 pdfauthor={David Fernando Gamboa Salazar},pdfsubject={Inverse spectral geometry}}
\makeatletter
\def\ps@robin{%
\def\@oddhead{\vbox{\hbox to\textwidth{\footnotesize\color{ink}\textsc{Robin eigenvalues of triangles}\hfil David Fernando Gamboa Salazar}\vskip 4pt\color{blue!40}\hrule}}%
\def\@oddfoot{\hfil\thepage\hfil}%
\let\@evenhead\@oddhead\let\@evenfoot\@oddfoot}
\makeatother
\newcommand{\sub}[1]{\subsection{#1}}
\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\begin{document}
\thispagestyle{plain}
\pdfbookmark[1]{Title and main theorem}{start}
\begin{center}
{\LARGE\bfseries\color{ink} The first three Robin eigenvalues\\[4pt] do not determine a triangle\par}
\medskip
{\large David Fernando Gamboa Salazar\par}
\smallskip
Version 2 \enspace$\cdot$\enspace 22 December 2026
\end{center}
\begin{abstract}
For every $\alpha>0$, there exist a right scalene triangle and an acute scalene triangle with the same first three Robin eigenvalues. Their areas differ, their first four eigenvalues are simple, and their fourth eigenvalues differ by more than $0.04828627\,\alpha^2$. One perturbation in a cube of radius $10^{-8}$ at unit parameter gives the pair for every $\alpha$ by dilation. A four-band Poincar\'e inequality bounds the fifth eigenvalue from below. Polynomial flux certificates give the quadratic error bounds needed for a fixed point argument. We formalize the proof in Lean 4 for the weak Robin problem on the full distributional space $H^1(T)$, including the trace construction and completeness of the eigenfunctions in $L^2(T)$.
\end{abstract}
\section{The inverse problem}\label{intro}
Let $\lambda_j(T,\alpha)$ be the eigenvalues of $-\Delta$ on an open Euclidean triangle with $\partial_n u+\alpha u=0$ on all three sides, ordered increasingly from $j=1$ and counted with multiplicity. We use the outward normal and the weak formulation in Section~\ref{var}. We ask whether the first three eigenvalues determine $T$ up to congruence when $\alpha>0$ is known. The size of $T$ is among the unknowns.

Write $T(U,V,W)$ for the triangle with vertices $(0,0),(U,0),(W,V)$. Set $r=10^{-8}$, $C=[-r,r]^3$ and
\begin{align*}
 A(d)&=(0.2174089230480102+d_1,\ 1,\ 0),\\
 B(d)&=(0.2159284375046017+d_2,\ 1.0060818614824194+d_3,\ 0.09).
\end{align*}
\begin{theorem}\label{main}
There exists $d\in C$ such that for every $\alpha>0$ the triangles $P=\alpha^{-1}T(A(d))$ and $R=\alpha^{-1}T(B(d))$ satisfy
\begin{align*}
 \lambda_i(P,\alpha)&=\lambda_i(R,\alpha) \qquad (i=1,2,3),\\
 \lambda_4(R,\alpha)-\lambda_4(P,\alpha)&>0.04828627\,\alpha^2 .
\end{align*}
Both triangles are scalene, $P$ is right, $R$ is acute, and $|R|<|P|$. They are nonsimilar. Their first four eigenvalues are simple.
\end{theorem}
\begin{center}
\includegraphics[width=.86\linewidth]{pair.pdf}\\[-1pt]
{\small The two centers at unit parameter, drawn to the same scale.}
\end{center}
\noindent All finite decimals in the estimates are exact. The coordinates at $d=0$ are centers of certified intervals. The theorem asserts existence inside the cube and leaves uniqueness open.

\sub{Context and consequences}
The moduli space of triangles up to congruence has three real parameters. In the Dirichlet case, Antunes and Freitas \cite{AF} studied how much geometric information is retained by three eigenvalues. G\'omez-Serrano and Orriols \cite{GO} proved nonuniqueness for indices $1,2,4$. A recent preprint of Liu \cite{Liu} reports rigidity for indices $1,2,3$ and nonuniqueness for the other triples. Our argument is independent of those results.

In his discussion of polygonal open problems, Laugesen \cite[pp.~15--16]{Laugesen} suggests an analogous determination by the first three eigenvalues for nonzero Robin parameter. Theorem~\ref{main} answers this question negatively for every positive parameter. The boundary condition makes the scale relevant. If a domain is dilated by $a>0$, then
\begin{equation}\label{scaling}
 \lambda_i(aT,\alpha)=a^{-2}\lambda_i(T,a\alpha).
\end{equation}
Indeed the Dirichlet energy, boundary mass and interior mass acquire the factors $1,a,a^2$, respectively. We need only construct the pair at $\alpha=1$. The same rescaling explains why a fixed-domain limit as $\alpha\to\infty$ imposes no rigidity on the shrinking pairs of the theorem.

Inside $C$ one has $V>U>2W\ge0$. The squared side lengths in increasing order are $U^2$, $V^2+W^2$, and $V^2+(U-W)^2$. The angle at the origin is largest and the dot product of its two side vectors is $UW$. Moreover,
\[
 0.2174089230480102-r >
 (0.2159284375046017+r)(1.0060818614824194+r).
\]
Thus the geometric conclusions hold throughout $C$. The first three eigenvalues alone cannot recover area or distinguish right from acute triangles. We do not treat equal-area pairs or negative parameters. Optimization of the first eigenvalue under geometric constraints is a different question, studied for instance in \cite{KLV,Davies}.

\sub{How the proof finds an exact match}
Each center admits four approximate modes. An accurate residual places some eigenvalue near an approximate mode, but it does not determine the index. We first prove a lower bound for the fifth eigenvalue by using four band integrals as linear constraints. The four disjoint residual windows then identify all four modes, even after a small deformation.

The decisive gain comes from estimating the error in a Rayleigh quotient by the \emph{square} of the dual residual once the index is known. The first three quotients of fixed, transported polynomials admit an explicit linear approximation. The error is small enough that the image of a continuous correction map stays inside $C$. No differentiability of an ordered eigenvalue at a possible crossing is required. Section~\ref{fixed} completes the argument. Sections~\ref{arithmetic} and~\ref{formal} give the certificate specification and the precise scope of verification.

\section{The variational spectrum}\label{var}
On an open triangle $T$, let $H^1(T)$ consist of the real $L^2(T)$ functions whose two distributional first derivatives belong to $L^2(T)$. With boundary values interpreted as traces, set
\[
 M_T(u)=\int_T u^2,\qquad Q_{T,\alpha}(u)=\int_T|\nabla u|^2+
                   \alpha\int_{\partial T}u^2\dd s .
\]
We use the same symbols for polarized forms. The variational equation is $Q_{T,\alpha}(u,v)=\lambda M_T(u,v)$ for all $v\in H^1(T)$, with $u\ne0$. The eigenvalues are the min--max values
\begin{equation}\label{minmax}
 \lambda_j(T,\alpha)=
 \inf_{\substack{S\subset H^1(T)\\\dim S=j}}\ \max_{0\ne u\in S}
                    \frac{Q_{T,\alpha}(u)}{M_T(u)}.
\end{equation}
Here $S$ ranges over linear subspaces. We identify this domain with the completion used for the certificates and show how to recover the same eigenvalues from ambient smooth trials.

\sub{The fixed reference triangle}
Put $\Delta=\{(s,t):s,t>0,\ s+t<1\}$, $J=\left(\begin{smallmatrix}U&W\\0&V\end{smallmatrix}\right)$ and $D=UV$, with $U,V>0$. Write $f=u\circ J$. Dividing both physical forms by $D$ gives
\begin{equation}\label{forms}
 M(f)=\int_\Delta f^2,\qquad
 q_\alpha(f)=\int_\Delta |J^{-T}\nabla f|^2+
 \alpha\sum_{e=0}^2|J^{-T}\nu_e|\int_0^1f_e^2 .
\end{equation}
In order, the edge parametrizations are $(s,0),(s,1-s),(0,s)$ and the outward conormals are $(0,-1),(1,1),(-1,0)$. The speed of the image of edge $e$ is $D|J^{-T}\nu_e|$. Thus the diagonal already includes its length factor.

Let $\mathcal H$ be the closure in $L^2(\Delta)^3$ of the triples $(f,f_s,f_t)$ obtained by restricting ambient smooth functions. Let $\mathcal G$ be the closure of the polynomial tuples
\[
 (f,f_s,f_t,f_0,f_1,f_2),\qquad f\in\R[s,t],
\]
in $L^2(\Delta)^3\times L^2(0,1)^3$. We use the Hilbert sum norm. The maximum of the component norms gives the same topology.

\begin{lemma}\label{density}
Projection onto the first three entries gives a continuous linear isomorphism from $\mathcal G$ onto the graph of the distributional gradient in $L^2(\Delta)^3$. The last three entries are the continuous extensions of edge restriction on smooth functions.
\end{lemma}
\begin{proof}
The vector field $b=(3s-1,3t-1)$ has dot product one with each conormal along the corresponding edge. Integrating $\operatorname{div}(bf^2)$ and using $|b_i|\le 2$ gives
\begin{equation}\label{trace}
 \sum_e\norm{f_e}_2^2\le14\norm f_2^2+4\norm{f_s}_2^2+4\norm{f_t}_2^2.
\end{equation}
For example, $4|f||f_s|\le 2f^2+2f_s^2$ bounds one cross term. Applying \eqref{trace} to differences proves that the projection is injective with closed range in $\mathcal H$.

For an ambient smooth $f$, write
\begin{align*}
 f(s,t)=f(0,0)&+\int_0^s f_s(x,0)\dd x+\int_0^t f_t(0,y)\dd y\\
 &+\int_0^s\int_0^t f_{st}(x,y)\dd y\dd x .
\end{align*}
Approximate the first two integrands by univariate polynomials and the last by bivariate polynomials, uniformly on the unit intervals and square, by Stone--Weierstrass. Integrating gives a polynomial in $s,t$. Errors at most $\epsilon$ in the integrands give errors at most $3\epsilon$ in the function and $2\epsilon$ in each first derivative. All six components converge, so the range is $\mathcal H$ and the last three projections agree with smooth restriction.

Testing against $\varphi\in C_c^\infty(\Delta)$ and passing to the limit shows that every triple in $\mathcal H$ satisfies the weak derivative identities. For the converse, let $f,g_1,g_2\in L^2(\Delta)$ with $\partial_i f=g_i$ in distributions. Extend the three functions by zero \emph{separately}, writing a tilde for each extension. We never differentiate the zero extension across the boundary.

For $\epsilon=1/(n+2)$, $n\ge0$, put $a=1-\epsilon$, $c=(1/3,1/3)$ and $b_\epsilon(z)=az+\epsilon c$. Choose a nonnegative smooth kernel $K_\epsilon$ of integral one supported in the closed sup-norm ball of radius $\epsilon/8$ about zero. For $h\in L^2(\R^2)$ set
\[
 S_\epsilon h(z)=\int_{\R^2}h(y)K_\epsilon(b_\epsilon(z)-y)\dd y .
\]
For $z\in\overline\Delta$, both coordinates of $b_\epsilon(z)$ and their deficit from unit sum are at least $\epsilon/3$. Moving by $\epsilon/8$ in each coordinate decreases the deficit by at most $\epsilon/4$. Thus the kernel as a function of $y$ is an admissible interior test. Differentiating the smooth convolution and using the two weak identities gives
\[
 \partial_i S_\epsilon\widetilde f(z)=aS_\epsilon\widetilde g_i(z)
 \qquad (z\in\Delta,\ i=1,2).
\]
Jensen's inequality and the substitution $w=b_\epsilon(z)$ give
\[
 \|S_\epsilon h\|_{L^2(\Delta)}^2
 \le a^{-2}\int_{\R^2}(|h|^2*K_\epsilon)(w)\dd w
 = a^{-2}\|h\|_{L^2(\R^2)}^2 .
\]
Since $a\ge1/2$, the norms of the restriction operators are at most two. For continuous compactly supported $h$, uniform continuity gives $S_\epsilon h\to h$ uniformly on $\overline\Delta$. Density and the uniform bound give convergence in $L^2(\Delta)$ for every $h\in L^2(\R^2)$. Applying this to all three extensions and using $a\to1$ proves convergence of the smooth triples to $(f,g_1,g_2)$.
\end{proof}

The same identification holds on $T=J\Delta$. In the weak derivative identities, changing variables and composing the tests with $J^{-1}$ gives $\nabla(u\circ J)=J^T(\nabla u)\circ J$. The inverse substitution proves the converse. The pullback and its inverse are bounded on the two graphs. Smooth density therefore transports the three traces to $T$, where integration along each side uses its physical speed in \eqref{forms}.

\sub{Compactness by polynomial degree}\label{compactness}
The interior value determines the tuple. In fact the weak derivative identities give both derivative components uniquely, and \eqref{trace} then determines the traces. There is also a direct argument on $\mathcal G$. If the value vanishes and $a,b$ are the remaining interior components, integration by parts gives, for all polynomials $p$,
\[
 \langle a,p\rangle=\langle f_1,p_1\rangle-\langle f_2,p_2\rangle,\qquad
 \langle b,p\rangle=\langle f_1,p_1\rangle-\langle f_0,p_0\rangle .
\]
Test the first against $s(1-s-t)p$ and the second against $t(1-s-t)p$. The boundary expressions vanish. Approximate $a,b$ by their polynomial component sequences. Positivity of both multipliers almost everywhere yields $a=b=0$.

For compactness, put $z=(s,t)^T$ and
\[
 \mathcal E(f,g)=\int_\Delta\nabla f^T(\operatorname{diag}(z)-zz^T)\nabla g.
\]
The matrix annihilates the conormal on every side. For $v_{ij}=s^it^j$ and $k=i+j$, integration by parts gives
\begin{align*}
 \mathcal E(f,v_{ij})={}&k(k+2)M(f,v_{ij})\\
              &-i^2M(f,v_{i-1,j})-j^2M(f,v_{i,j-1}),
\end{align*}
omitting terms with zero coefficient. In particular the layer of degree at most $k$ orthogonal in mass to all lower degrees has energy $k(k+2)$ times its mass. Distinct layers are energy-orthogonal by symmetry. Decomposing a polynomial into these layers yields, for the orthogonal projection $P_n$ onto total degree at most $n$,
\[
 n^2\norm{f-P_nf}_2^2\le\mathcal E(f,f)\le 2\norm f_{\mathcal G}^2 .
\]
The upper bound follows by dropping the negative square. Density extends the estimate to $\mathcal G$. Hence the mass inclusion $I$ into $L^2(\Delta)$ is a norm limit of finite-rank maps.

\sub{From the spectrum to smooth trials}\label{trials}
For fixed $J$ and $\alpha>0$, $q_\alpha+4M$ defines a squared Hilbert norm equivalent to the squared graph norm. The space is infinite dimensional, as seen from the independent polynomials $s^n$. The compact, positive, injective operator $I^*I$ in this energy inner product has a complete orthonormal eigenbasis with eigenvalues $t_j>0$ in decreasing order. Dividing these basis vectors by $\sqrt{t_j}$ gives mass-orthonormal modes $\phi_j$ with eigenvalues $\lambda_j=t_j^{-1}-4$. Thus, for $z_j=M(f,\phi_j)$,
\begin{equation}\label{expansion}
 M(f)=\sum_j z_j^2,\qquad q_\alpha(f)=\sum_j\lambda_j z_j^2 .
\end{equation}
This proves \eqref{minmax} by taking the span of the first $j$ modes and, in any $j$-dimensional space, a nonzero vector mass-orthogonal to the first $j-1$ modes.

The modes are complete in $L^2(\Delta)$. Indeed the scalar smoothing estimate in Lemma~\ref{density} gives density of $H^1(\Delta)$ in $L^2(\Delta)$. If $g\in L^2(\Delta)$ is orthogonal to every mode, take $f_n\in H^1(\Delta)$ tending to $g$ in $L^2$. By \eqref{expansion} and Bessel's inequality,
\[
 \norm{f_n}_2^2=\sum_j |M(f_n-g,\phi_j)|^2\le\norm{f_n-g}_2^2.
\]
Hence $g=0$. The map $u\mapsto\sqrt D\,(u\circ J)$ is unitary on the mass spaces, so the physical modes are complete as well.

This list also exhausts the weak eigenvalues. If $u$ solves the weak equation at $\lambda$, symmetry gives $(\lambda_j-\lambda)M(u,\phi_j)=0$ for every $j$. By \eqref{expansion} at least one coefficient is nonzero when $u\ne0$. If $\lambda_i$ occurs at a single index, apply the same expansion to $u-M(u,\phi_i)\phi_i$ to see that its mass is zero. Injectivity then gives $u=M(u,\phi_i)\phi_i$. This proves simplicity in the weak sense.

\begin{proposition}\label{smooth}
For each $j\ge1$, the set of $L$ admitting $j$ functions $u_i\in C^\infty(\R^2)$ such that for every $c\in\R^j$ with $\norm c_\infty=1$,
\[
 u=\sum_i c_i u_i,\qquad M_T(u)>0,\qquad Q_{T,\alpha}(u)<L M_T(u)
\]
is exactly $(\lambda_j(T,\alpha),\infty)$.
\end{proposition}
\begin{proof}
Positive mass makes the restricted family independent. On the compact coefficient sphere the quotient attains a maximum strictly below $L$, proving one inclusion. Conversely if $L>\lambda_j$, the first $j$ modes satisfy both strict inequalities. Continuity of the two forms and compactness of that sphere give a neighborhood of this frame where the inequalities still hold for all the coefficients. Use Lemma~\ref{density} in each component, followed by the inverse affine substitution, to obtain ambient smooth trials.
\end{proof}

\section{A lower bound for the fifth eigenvalue}\label{bands}
At either center, cut the physical triangle into four horizontal bands $S_i$ at the following values of $y/V$,
\[
 0,\qquad .237,\qquad .483,\qquad .735,\qquad 1 .
\]
The reference area of a band $p<t<q$ is $(q-p)(1-(p+q)/2)$. Put $K=161.001$.
\begin{proposition}\label{cut}
For both center triangles and every $u\in H^1(T)$,
\begin{equation}\label{fourband}
 K\left(\int_Tu^2-\sum_{i=1}^4\frac{(\int_{S_i}u)^2}{|S_i|}\right)
 \le\int_T|\nabla u|^2+\int_{\partial T}u^2\dd s .
\end{equation}
Consequently $\lambda_5(T,1)\ge K$.
\end{proposition}

\sub{An affine weight that can vanish at an endpoint}
Suppose $w$ is affine, nonnegative on $[0,1]$ and positive in its interior. Let $m$ be a polynomial with $\int_0^1 wm=0$. On the interior put
\[
 g(x)=\frac{\int_0^x w(t)m(t)\dd t}{w(x)},\qquad b=w',\quad
 k=3.14,\quad L(x)=-k\tan(k(x-1/2)).
\]
Both endpoint values of $g$ are zero. If $w$ vanishes at an endpoint, the numerator vanishes there to order at least two, so the quotient extends smoothly. Since $k<\pi$, $L$ is regular. Using $L'=-k^2-L^2$ and $w(m-g')=bg$ gives
\begin{align*}
 w(m'^2-k^2m^2)
 &= \big[k^2(wL+b/2)g^2-2k^2wgm\big]' + w(m'+k^2g)^2\\
 &\quad + k^2w\left[\left((m+g')/2-Lg\right)^2+\tfrac34(m-g')^2\right].
\end{align*}
Integrate and use $k^2>9.85$. Rescaling to any interval of length at most $h$ gives the weighted estimate
\begin{equation}\label{weighted}
 9.85\int wm^2\le h^2\int w(m')^2,\qquad \int wm=0 .
\end{equation}
This includes both constant width and the vanishing width at the apex of the triangle.

\sub{Splitting the variance}
It suffices to prove \eqref{fourband} for polynomials of arbitrary degree by Lemma~\ref{density}. Fix one band $S$ and let $a,h$ bound its width and height, respectively. For $y$ in its vertical interval put
\[
 l=Wy/V,\quad w=U(1-y/V),\quad v(z,y)=u(l+wz,y),\quad
 \bar u(y)=\int_0^1v(z,y)\dd z .
\]
Hereafter a single integral in $y$ runs over the band. Write $X(z,y)=u_x(l+wz,y)$, $Y(z,y)=u_y(l+wz,y)$ and $s(z)=(W-Uz)/V$. The derivative of the polynomial mean is
\[
 m(y)=\bar u'(y)=\int_0^1 (Y+sX)\dd z,\qquad
 \int_0^1s^2\dd z=\frac{W^2-UW+U^2/3}{V^2}\le .127^2 .
\]
The last inequality holds at both centers. Subtracting the band average $u_S=|S|^{-1}\int_Su$ gives the orthogonal decomposition
\[
 \int_S(u-u_S)^2=O+N,\quad
 O=\int_S(u-\bar u)^2,\qquad N=\int w(\bar u-u_S)^2\dd y .
\]
Applying \eqref{weighted} to each section and then to the mean gives
\begin{equation}\label{split}
 O\le \frac{a^2}{9.85}\int_Su_x^2,\qquad
 N\le\frac{h^2}{9.85}\int wm^2\dd y .
\end{equation}
In the second estimate the centering identity is $\int w(\bar u-u_S)\dd y=0$.

\sub{Using the side energy}
At fixed $y$ integration by parts gives
\[
 \bar u=\tfrac12(v(0,y)+v(1,y))-\int_0^1(z-\tfrac12)v_z(z,y)\dd z .
\]
Choose $\gamma>0$. For $t=w/\gamma>0$, Cauchy--Schwarz on the two endpoint values together with $v_z/\sqrt t$ gives
\[
 \bar u^2\le (1/2+t/12)\left(v(0,y)^2+v(1,y)^2+
                                  t^{-1}\int_0^1v_z^2\dd z\right).
\]
Multiply by $w$, substitute $v_z=wX$, and integrate. Writing $B_*=\int(v(0,y)^2+v(1,y)^2)\dd y$, we obtain
\begin{equation}\label{side}
 N\le\int w\bar u^2\dd y\le\tau\left(B_*+\gamma\int_Su_x^2\right),
 \qquad \tau=a/2+a^2/(12\gamma).
\end{equation}
The point $w=0$ costs nothing in this integral. The traces in $B_*$ are those of the original $u$. Subtracting a band average on the boundary could increase the Robin energy.

\sub{Choice of constants and the shear term}
Put $b_*=(K-c)h^2/9.85$ and $d_*=1-\gamma-Ka^2/9.85$. The last column below is a lower bound for $(1-b_*)d_*-.127^2 b_*$. The two preceding columns are upper bounds. The width and height bounds follow from $U\le.218$ and $V\le1.007$.
\begin{center}\small
\begin{tabular}{@{}crrrrrrr@{}}\toprule
Band & $a$ & $h$ & $\gamma$ & $c$ & $c\tau$ & $b_*$ & Margin\\\midrule
1 & .218 & .239 & .04 & 4 & .833 & .911 & .0017\\
2 & .167 & .248 & .13 & 9 & .913 & .950 & .0057\\
3 & .113 & .254 & .20 & 15 & .928 & .957 & .0104\\
4 & .058 & .267 & .25 & 32 & .964 & .934 & .0310\\\bottomrule
\end{tabular}
\end{center}
In each row $d_*>0$ and $b_*(d_*+\int_0^1s^2)\le d_*$. At fixed $y$, temporarily abbreviate $b=b_*$, $d=d_*$. Expand the following nonnegative integral, using $m=\int_0^1(Y+sX)\dd z$,
\begin{align*}
 0&\le\int_0^1\left[d(Y-bm)^2+(dX-bms)^2\right]\dd z\\
  &=d\int_0^1(Y^2+dX^2)\dd z-2dbm^2+b^2m^2\left(d+\int_0^1s^2\dd z\right)\\
  &\le d\left(\int_0^1(Y^2+dX^2)\dd z-bm^2\right).
\end{align*}
Multiplying by $w/d$ and integrating in $y$ proves, by \eqref{split},
\[
 (K-c)N\le \int_S (u_y^2+d_* u_x^2).
\]
Since $c\tau\le 1$, \eqref{side} bounds $cN$ by $B_*+\gamma\int_Su_x^2$. Add these estimates to the bound for $KO$ in \eqref{split}. The coefficient of $\int_Su_x^2$ is exactly one, so
\[
                  K(O+N)\le\int_S|\nabla u|^2+B_* .
\]
Summing proves \eqref{fourband}, since the two physical side measures dominate $\dd y$ and the base contribution is nonnegative. No energy has been charged on an artificial cut. Every five-dimensional trial space contains a nonzero vector annihilated by the four band integrals. The min--max principle gives the last assertion of Proposition~\ref{cut}.\hfill$\square$

\section{Certified approximate eigenfunctions}\label{residual}
Use physical coordinates on a center triangle in this section. Denote the mass by $M_T$ and the center form $Q_{T,1}$ by $a_0$. A witness consists of a real polynomial $p$, a polynomial vector field $\sigma$ and a rational number $E$. Put
\[
 \eta^2=\int_T\left(\abs{\nabla p-\sigma}^2+
 \tfrac14(\operatorname{div}\sigma+Ep)^2\right)+
 \int_{\partial T}(p+\sigma\cdot n)^2.
\]
Integration by parts gives, for every $g\in H^1(T)$,
\begin{align*}
 a_0(p,g)-E M_T(p,g)
 &=\int_T(\nabla p-\sigma)\cdot\nabla g
 -\int_T(\operatorname{div}\sigma+Ep)g\\
 &\quad+\int_{\partial T}(p+\sigma\cdot n)g .
\end{align*}
Hence the absolute value is bounded by $\eta\sqrt{a_0(g)+4M_T(g)}$. The identity follows first on polynomials, then by continuity in the graph norm. It requires no strong boundary condition on $p$.

\sub{Eight rational witnesses}\label{witnesses}
The numerical appendix to the \TeX{} source gives all coefficients, with the format specified in Section~\ref{arithmetic}. The polynomials are expressed in $(s,t)=J^{-1}(X,Y)$ and the components of $\sigma$ are Cartesian. The common coefficient denominator is $10^{30}$. Each polynomial has total degree at most $44$.
\begin{center}\small
\begin{tabular}{@{}lrrr@{}}\toprule
Mode & $E^A$ & $E^B$ & Upper bound on $\eta$\\\midrule
1 & $16.5696982199979$ & $16.5696982199979$ & $4.3\cdot10^{-6}$\\
2 & $43.8864549147910$ & $43.8864549147909$ & $4.3\cdot10^{-6}$\\
3 & $85.8529581484320$ & $85.8529581484320$ & $4.3\cdot10^{-6}$\\
4 & $144.5867947325773$ & $144.6351100132519$ & $8.1\cdot10^{-6}$\\\bottomrule
\end{tabular}
\end{center}
For each row and each triangle the exact checks give the indicated bound on $\eta$ and
\[
 .999\le M_T(p)\le1.001,\qquad
 \left|a_0(p)/M_T(p)-E\right|\le 10^{-12}.
\]
All edge lengths and reciprocals are enclosed by rational inequalities. Section~\ref{arithmetic} describes the integer evaluation. In particular, the computed Rayleigh quotient alone is never used to assign a mode index.

\sub{Normalization across triangles}
We keep the center mass fixed during deformation. The unit vector in physical coordinates is $f=p/\sqrt{M_T(p)}$. For the divided reference mass in \eqref{forms} it is $\sqrt D\,p/\sqrt{M_T(p)}$. Indeed, for a reference test function the physical residual is divided by $D$ and its normalized trial vector acquires the factor $\sqrt D/\sqrt{M_T(p)}$. The physical energy norm of the test function contributes another factor $\sqrt D$. Thus the bound in either convention is $\eta/\sqrt{M_T(p)}$ times the shifted test norm.

\sub{How to obtain the trial data}
One can search for the witnesses by the Rayleigh--Ritz method in bivariate polynomials of total degree at most $44$, followed by a least-squares problem for the flux. In detail, fix $p,E$ and minimize the displayed expression for $\eta^2$ over vector polynomials of that degree. Its quadratic part contains the full squared $L^2$ norm of $\sigma$, so the minimizer is unique. Testing its normal equation against a vector polynomial $\tau$ gives
\begin{align*}
 \int_T\left(\sigma\cdot\tau+\tfrac14\operatorname{div}\sigma\operatorname{div}\tau\right)
 +\int_{\partial T}(\sigma\cdot n)(\tau\cdot n)
 =-\left(1+\tfrac E4\right)\int_T p\,\operatorname{div}\tau .
\end{align*}
Here the boundary terms involving $p$ cancel by integration by parts. After rounding the coefficients, the proof checks the resulting residual directly. It never relies on accuracy guarantees for a floating-point eigenvector or linear solve.

\section{Uniform estimates and mode identification}\label{uniform}
\sub{A second-order form bound}
For either center keep functions on that triangle and pull back the perturbation at $d$ with area change divided out. Here $(u,v)$ denotes $(d_1,0)$ or $(d_2,d_3)$ as appropriate. The affine map from the center has matrix $H=I+C_d$, with
\[
 C_d=\begin{pmatrix}u/U&-Wu/(UV)\\0&v/V\end{pmatrix},\qquad
 \delta=\norm{C_d}\le\norm{C_d}_{\mathrm F}\le4.8r .
\]
The pulled form $a_d$ replaces the gradient by $H^{-T}\nabla$ and weights each boundary edge by $\norm{H^{-T}n}$. If $\ell_d$ denotes its linear part in $d$, then
\[
 |a_d(f)-a_0(f)|\le 10r\,a_0(f),\qquad
 |a_d(f)-a_0(f)-\ell_d(f)|\le100r^2 a_0(f).
\]
Indeed for $D_*=H^{-T}-I$, $\norm{D_*}\le\delta/(1-\delta)$ and
$\norm{D_*+C_d^T}\le\delta^2/(1-\delta)$. For squared lengths the relative variation is at most $2\norm{D_*}+\norm{D_*}^2$ and the linearization error at most $2\norm{D_*+C_d^T}+\norm{D_*}^2$. For unit vectors and ordinary lengths use
$2(\norm z-1)=\norm z^2-1-(\norm z-1)^2$ with $z=H^{-T}n$. These bounds give the displayed constants. Polarization by rescaling gives the bilinear bound $10r\sqrt{a_0(f)a_0(g)}$. For any two points in the cube the first bound holds with $r$ replaced by their $\ell^\infty$ distance and the first point as base. Indeed $U\ge.2159$, $V\ge1$, $|W|\le.09$ bound the three entry factors by $4.64,.418,1$, whose squared sum is below $4.8^2$.

\sub{Transporting the residual}
Retain $f$ from Section~\ref{residual} and set $\rho_d=a_d(f)$ and $\norm g_{H_d}^2=a_d(g)+4M(g)$, where $M=M_T$ is the center mass. The triangle inequality and the form comparison bound the dual residual at the \emph{fixed} $E$ by
\[
 \epsilon_d=\frac{\eta/\sqrt{.999}+10r\sqrt{\rho_0}}{\sqrt{1-10r}}
 \ \le\ \begin{cases}5.4\cdot10^{-6}&i\le3,\\2\cdot10^{-5}&i=4.\end{cases}
\]

\sub{Locating the first four eigenvalues}
Proposition~\ref{cut} and form comparison give $\lambda_5(d)\ge(1-10r)161.001>161$ throughout $C$. The two-point comparison and min--max also give continuity of each ordered eigenvalue. Write $z_j$ for the mass coefficients of the unit witness in the moving eigenbasis. For any $N$, test the dual residual against
\[
 g_N=\sum_{j=1}^N\frac{\lambda_j(d)-E}{\lambda_j(d)+4}\,z_j\phi_j .
\]
The result is $\norm{g_N}_{H_d}^2$, which is at most $\epsilon_d\norm{g_N}_{H_d}$. Passing to the limit in the nonnegative partial sums gives
\begin{equation}\label{residues}
 \sum_j\frac{(\lambda_j(d)-E)^2}{\lambda_j(d)+4}\,|z_j|^2\le\epsilon_d^2 .
\end{equation}
If every distance to $E$ were at least $.01$, then
$(\lambda_j+4)/(\lambda_j-E)^2\le 100+149\cdot10^4$. We would have $1=\sum|z_j|^2\le1490100(2\cdot10^{-5})^2<1$. Thus each of the four disjoint windows of radius $.01$ contains an eigenvalue. All four are below the fifth cutoff, hence simple and correctly indexed.

\section{An exact coincidence in the cube}\label{fixed}
\sub{Quadratic spectral error}
Let $z_j$ be the mass coefficients of $f$ in a mass-unit eigenbasis of $a_d$. For the mode indexed by $i$, subtract $\lambda_i(d)$ from its Rayleigh quotient. Suppressing the $d$ argument,
\[
 |\rho_d-\lambda_i|\le\sum_{j\ne i}|\lambda_j-\lambda_i||z_j|^2
 \le\epsilon_d^2\sup_{j\ne i}
 \frac{|\lambda_j-\lambda_i|(\lambda_j+4)}{(\lambda_j-E_i)^2}.
\]
The last step uses \eqref{residues}. If $g$ bounds $|\lambda_j-E_i|$ from below for $j\ne i$, the last supremum is at most $(1+.01/g)(1+(E_i+4)/g)$. Use $g_1=27$, $g_2=27$, $g_3=41$, $g_4=14$. The factors are less than $4$ for the first three and $13$ for the fourth. In particular $|\lambda_4-E_4|<13(2\cdot10^{-5})^2+10r\cdot145+10^{-12}<1.5\cdot10^{-5}$. More precisely the difference $E_4^B-E_4^A$ is $.0483152806746$. Subtracting $2(13(2\cdot10^{-5})^2+10r\cdot145+10^{-12})$ leaves more than $.04828627$. For $i\le3$, the same calculation gives $|\lambda_i-E_i|<4(5.4\cdot10^{-6})^2+10r\cdot86+10^{-12}<10^{-5}$. These estimates apply to every $d\in C$. In particular, for $T=T(A(d))$ or $T(B(d))$, using the corresponding column $E$, we have
\begin{equation}\label{windows}
 \left|\lambda_i(\alpha^{-1}T,\alpha)-\alpha^2 E_i\right|
 <\alpha^2
 \begin{cases}
 10^{-5}& 1\le i\le 3,\\
 1.5\cdot 10^{-5}&i=4 .
 \end{cases}
\end{equation}
The spectral expansion in Section~\ref{trials} turns the index isolation into one-dimensionality of each weak eigenspace.

\sub{A linear approximation to the three differences}
Let $F(U,V,W)$ collect the first three ordered eigenvalues of $T(U,V,W)$ at unit parameter and let $G(d)=F(A(d))-F(B(d))$. The linear terms for the fixed witnesses come from
\[
 \ell_d(f)=-2\int \nabla f^T C_d^T\nabla f-\sum_e (n_e^T C_d n_e)\int_e f^2 .
\]
The moment bounds check each of the nine relevant coefficients of the first three \emph{differences} of Rayleigh quotients to within $10^{-6}$ of the corresponding entry of
\[
 L=10^{-6}\begin{pmatrix}
 -59444378&60347182&5093886\\
 -104435408&104434216&41241573\\
 -143729400&140905203&109460391
 \end{pmatrix}.
\]
The polynomials are fixed under pullback. The two center Rayleigh quotients in each row differ by at most $3\cdot10^{-12}$ by Section~\ref{witnesses}. Summing the two spectral errors, center mismatch, coefficient errors and two quadratic form remainders gives
\[
 \norm{G(d)-Ld}_\infty
 \le 8(5.4\cdot10^{-6})^2+3\cdot10^{-12}+3\cdot10^{-6}r+200\cdot86r^2
 < 2.5\cdot10^{-10}.
\]

\sub{Brouwer's fixed point theorem}
The determinant of $L$ is $-445482740037090089754/10^{18}$. The largest absolute row sum of $L^{-1}$ is less than $31$, by exact rational elimination. Consequently the continuous map
\[
 d\longmapsto -L^{-1}\big(G(d)-Ld\big)
\]
sends the closed cube into itself, since $31\cdot2.5\cdot10^{-10}<10^{-8}$. A fixed point satisfies $G(d)=0$. Combining \eqref{scaling} with the geometry in Section~\ref{intro} proves Theorem~\ref{main}.\hfill$\square$

\sub{A direct fixed point verification}
For completeness, the following elementary three-dimensional argument gives the version of Brouwer used above. Let $f:C\to C$ be continuous and write $g=f-\mathrm{id}$. On a uniform cubical grid label each vertex with three bits. In direction $i$ give the lower and upper walls bits zero and one respectively. Elsewhere use bit one for $g_i<0$ and zero otherwise. Bit zero always implies $g_i\ge0$, and bit one implies $g_i\le0$.

Some elementary cube has both values of every bit. To see this write the bits as $a,b,c$. On each positively directed grid edge from $p$ to $q$ put $b(p)(c(q)-c(p))$ and use the negative of this value for the reverse direction. Assign each oriented face the circulation of these edge values times $a$ at its coordinatewise least vertex. In a cube the sum over outward oriented faces vanishes if any bit is constant. For constant $a$ the edges cancel in pairs. For constant $b$ the circulation telescopes, and for constant $c$ all edge values vanish.

Sum over all cubes. Interior faces cancel. The lower $a$ wall contributes zero and the $b$ and $c$ walls give zero circulation. The upper $a$ wall has total circulation one, since on its perimeter only the side with $b=1$ contributes and there $c$ goes from zero to one. Thus some cube has nonzero sum, as claimed. If $\norm g_\infty$ had strictly positive minimum on $C$, uniform continuity on a sufficiently fine grid would force a component of maximal absolute value at a vertex to have the same strict sign throughout that cube. This contradicts the presence of both bits in that direction.

\section{Reconstructing the certificates}\label{arithmetic}
The numerical appendix appears as plain comment lines at the end of the distributed file \texttt{main.tex}. There are eight records, indexed by $A,B$ and modes $1,\ldots,4$. A line \texttt{\% E A 1} followed by a decimal supplies $E$. A line \texttt{\% ROW A 1 c i} followed by $45-i$ signed integers supplies the numerators of $s^it^j$ for $j=0,\ldots,44-i$. The keys \texttt{c}, \texttt{fx}, \texttt{fy} denote $p,\sigma_X,\sigma_Y$ respectively. Divide each integer by $10^{30}$. The $24$ triangular arrays contain $24\cdot1035=24840$ integers. In the verification archive \texttt{local/data.json} uses the same ordering and the Lean arrays transpose it.

Each witness contributes 17 rational entries. To describe the record, let $X=p_X$, $Y=p_Y$ denote the Cartesian derivatives in this paragraph. On each edge let $(h,k)$ be its outward conormal for the unit parameter interval and $l=\sqrt{h^2+k^2}$. In bottom, diagonal, left order the conormals are $(0,-U),(V,U-W),(-V,W)$. Write $P=\int_0^1p^2$, $Z=\int_0^1(h\sigma_X+k\sigma_Y)^2$ and $C_e=\int_0^1p(h\sigma_X+k\sigma_Y)$.

\sub{The record}
Store the mass and the following four quantities, with interior integrals taken on the physical triangle,
\begin{align*}
 &\int_T(X^2+Y^2),\qquad
 \int_T\big(|\nabla p-\sigma|^2+(\operatorname{div}\sigma+Ep)^2/4\big)+2\sum_e C_e,\\
 &\frac2U\int_T(X^2-WXY/V),\qquad \frac2V\int_T Y^2 .
\end{align*}
For each edge store $P,Z,(h^2-Whk/V)P/U,k^2P/V$. Add $lP$ to the first bulk value and $lP+Z/l$ to the second. For the last two, add their edge entries divided by $l$. The totals are $a_0(p)$, $\eta^2$ and the negatives of the $U,V$ form slopes. Divide the slopes by mass to obtain the corresponding quotient data.

\sub{Exact integration}
To reproduce the calculations directly, use
\[
 \partial_X=U^{-1}\partial_s,\qquad
 \partial_Y=V^{-1}(\partial_t-WU^{-1}\partial_s)
\]
and multiply reference volume integrals by $UV$. For every product the degree is at most $88$. The integral of $s^it^j$ on the simplex is $i!j!/(i+j+2)!$. On the diagonal in unit parameters it is $i!j!/(i+j+1)!$. On the bottom or left use the surviving pure power integral, with all terms containing the vanishing coordinate set to zero. The common denominator $90!$ clears all these weights. For a positive squared length $q$ take $n=\lfloor10^{24}\sqrt q\rfloor$ by integer square root. Enclose the length in $[n,n+1]/10^{24}$ and its inverse in $[10^{24}/(n+1),10^{24}/n]$. The edge entries multiplying these factors are nonnegative here, so substitution of the lower and upper endpoints bounds the totals. The signed cross term $2C_e$ has already been included exactly. Comparing the residual square to the square of the bound avoids taking a final square root.

\sub{Kernel evaluation}
The Lean implementation reduces each record to 18 bulk and 18 trace pairings. Each of the resulting 288 contractions is checked from the integer arrays.

Encode a numerator polynomial with $s^it^j$ at digit $i+89j$ in base $B=2^{1024}$. Multiply the two encodings and a reversed table with digit $8191-k$ equal to the scaled integration weight at index $k$. The signed digit at 8191 is the required contraction. Total absolute contributions are bounded by $2^{239+239+490}=2^{968}<B/2$. A separate proof controls signed carries. Divide by $90!\,10^{60}$ to recover a pairing. The generator only proposes values. Lean checks every table, array bound and contraction, and proves agreement with the real integrals.

The antiderivative check in the accompanying archive recomputes all $136$ fields independently of the packed products. A second check uses tensor quadrature with rational weights. As a sensitivity test, changing the first constant numerator by one while keeping the claimed contractions fixed causes kernel rejection.

\section{Formal statement and verification}\label{formal}
We use Lean 4.37.0 with mathlib v4.37.0. The file \texttt{PhysicalSpectrum.lean} gives two formulations. The theorem \texttt{Robin.PDE.localized\_pair} preserves the quantifier order of Theorem~\ref{main}. A single perturbation in $C$ works for all $\alpha>0$. For a given positive parameter, \texttt{Robin.PDE.weak\_pair} gives the geometric and spectral conclusions together with systems of weak eigenfunctions on both triangles.

The first eigenvalue has index zero in Lean. Simplicity includes a mass-unit solution and the assertion that every solution at that eigenvalue is a scalar multiple of it.

\sub{The domain and the equation}
The ambient $L^2$ representation stores the value and two derivatives as separate functions vanishing almost everywhere off $T$. In the namespace \texttt{Robin.PDE}, the theorem \texttt{represents\_iff} in \texttt{TriangleH1.lean} starts with ordinary functions $u,g_1,g_2$ measured only on $T$. The conditions that all three belong to $L^2(T)$ and that
\[
 \int_T (e_1g_1+e_2g_2)\varphi=-\int_T u\,\partial_e\varphi
 \qquad(e\in\R^2,\ \varphi\in C_c^\infty(T))
\]
are equivalent to the existence of a unique representing triple in the formal domain. Its value alone determines both derivatives. On $\Delta$, the corresponding identification with the completion is \texttt{Robin.Sobolev.mem\_iff\_distributionalJet}. Its proof constructs the inward smoothing of Lemma~\ref{density}.

The theorem \texttt{smooth\_dense} transports the approximation to the physical triangle. In \texttt{EdgeTrace.lean} the map extending an interval function constantly in a second unit coordinate is an isometry with closed range. The encoded traces of smooth functions lie in this range, hence so do the limits. Inverting the isometry gives continuous traces in $L^2([0,1])$. The theorem \texttt{edge\_smooth} identifies their values on smooth inputs.

With $\gamma_e$ the three physical edge parametrizations and $\ell_e$ their speeds, \texttt{solves\_integral} in \texttt{PhysicalRobin.lean} gives precisely
\[
 \int_T \nabla u\cdot\nabla v
 +\alpha\sum_{e=0}^2 \ell_e\int_0^1
  (\operatorname{Tr}_e u)(s)(\operatorname{Tr}_e v)(s)\dd s
 =\lambda\int_T uv
 \quad\text{for all }v\in H^1(T).
\]
Here $\operatorname{Tr}_e u=u\circ\gamma_e$ on smooth data. The theorem \texttt{solves\_smooth} proves equivalence to testing with all ambient smooth functions. Restricting to compactly supported interior tests gives $-\Delta u=\lambda u$ in distributions by \texttt{interior\_equation}. The boundary condition is understood in the weak sense. We make no assertion about pointwise normal derivatives, corner regularity or a separate strong operator domain.

\newpage
\sub{Spectral identification}
We take the physical min--max over mass-orthonormal frames. The normalized pullback $u\mapsto\sqrt{D}\,(u\circ J)$ preserves the mass and energy pairings in \eqref{forms}. The theorem \texttt{eigen\_eq} identifies every physical min--max value with the smooth Cartesian threshold in Proposition~\ref{smooth}. The theorem \texttt{weak\_iff} states that a nonzero weak solution exists exactly at the listed values. The theorem \texttt{exists\_modes} supplies the orthonormal modes and both expansions in \eqref{expansion}. In \texttt{MassBasis.lean}, \texttt{Modes.fourier} gives the norm-convergent expansion for every $L^2(T)$ function. The theorem \texttt{Robin.WeakModes.uniform} also proves the rescaled windows and the lower bound $161\alpha^2$ from the fifth index onwards throughout both boxes.

\sub{Reproducibility}
The separate verification package \texttt{robin-triangle-isospectrality} contains the proof sources and the checking scripts. The SHA-256 digest of the proof-source manifest, generated by running \texttt{sha256sum Lean/*.lean} in the C locale, begins with \texttt{55e50fc13c482bfb1e0aec3e}. The file \texttt{CheckPhysical.lean} checks the statements, the physical area, the edge speeds and the axiom dependencies of 25 declarations.

The build checked all 125 proof modules with warnings treated as errors. The kernel replay read 3,558 distinct project declarations and found no project axioms. It omitted 11 compiler-generated implementation helpers and confirmed 47 named results. The final theorem uses only propositional extensionality, classical choice and quotient soundness. Replay uses the same Lean kernel and takes the external imports as given.

The theorem \texttt{Robin.Section.all\_degrees} proves the band estimate without a degree cap. The theorem \texttt{Robin.Poly.all136} checks the rational moment identities from the arrays. The discovery programs and the separate rational checker play no role in the Lean proof.

\paragraph{Disclosure.}
OpenAI's ChatGPT and Codex were used extensively for mathematical exploration, proof development, certificate calculations, Lean programming, testing and preparation of the manuscript. These checks concern the stated formal results. They establish neither peer review nor historical priority.


\begin{thebibliography}{9}
\small
\bibitem{AF} P.~R.~S. Antunes and P. Freitas,
\emph{On the inverse spectral problem for Euclidean triangles},
Proc. R. Soc. A \textbf{467} (2011), 1546--1562.
\href{https://doi.org/10.1098/rspa.2010.0540}{doi:10.1098/rspa.2010.0540}.
\bibitem{Davies} J. Davies,
\emph{The equilateral triangle is the extremal triangle for the lowest Robin eigenvalue, for every boundary parameter},
\href{https://hexagonmath.org/2611.00691v1}{Hexagon 2611.00691v1}, preprint, 20 November 2026.
\bibitem{GO} J. G\'omez-Serrano and G. Orriols,
\emph{Any three eigenvalues do not determine a triangle},
J. Differential Equations \textbf{275} (2021), 920--938.
\href{https://doi.org/10.1016/j.jde.2020.11.002}{doi:10.1016/j.jde.2020.11.002}.
\bibitem{KLV} D. Krej\v{c}i\v{r}\'ik, V. Lotoreichik and T. Vu,
\emph{Reverse isoperimetric inequality for the lowest Robin eigenvalue of a triangle},
\arx{2204.03235}.
\bibitem{Laugesen} R.~S. Laugesen,
\emph{The Robin Laplacian --- spectral conjectures, rectangular theorems},
\arx{1905.07658}, especially pp.~15--16.
\bibitem{Liu} M. Liu,
\emph{Which three Dirichlet eigenvalues determine a triangle?},
\href{https://hexagonmath.org/2612.04818v1}{Hexagon 2612.04818v1}, preprint, 20 December 2026.
\end{thebibliography}
\end{document}